\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage{txfonts}
\usepackage{booktabs,array,enumitem,microtype,mathrsfs,float,needspace}
\usepackage{fancyhdr}
\newcommand{\runningtitle}{Local reconstruction and detection degrees}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdftitle={Local Reconstruction and Sharp Detection Degrees for Implications over Finite Fields},
  pdfkeywords={Finite fields, Horn implications, closure operators, extension degree, local reconstruction}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}
\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}
\newcommand{\A}{\mathbb A}
\newcommand{\MI}{\operatorname{MI}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\lcm}{\operatorname{lcm}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\cl}{c_\infty}
\newcommand{\Fk}{\overline{\F}_q}
\setlist{itemsep=2pt,topsep=4pt}
\allowdisplaybreaks[2]
\begin{document}
\title{Local Reconstruction and Sharp Detection Degrees\\[2pt]
for Implications over Finite Fields}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle
\begin{abstract}
An implication valid over a finite field can fail over its algebraic
closure. How far must one extend the field to find a counterexample?
What degree suffices to witness all failures in a single field? We measure the two costs
by extension degree and count the distinct polynomial zero tests
used to describe the objects and their labels. With $s$ affine linear
tests over $\F_q$ the two worst-case degrees coincide at
$\lfloor\log_q((q-1)(s+1)+1)\rfloor$. For $s$ quadratic tests the first
is $2^s$ for $s\ge5$. Restricting to finite geometric object sets
with a base-field point gives $2^{s-1}$ for every $s\ge1$.
The second cost can grow doubly exponentially even when the base
field already suffices to recover all implications by chaining
two-premise rules. We determine exactly when this local procedure
works and give matching bounds for the tradeoff between field count
and degree when unary rules suffice.
\end{abstract}



\section{What a finite observation can establish}\label{sec:intro}

Consider sixteen properties on a finite geometric locus cut out by
conditions over $\F_2$. In the example of Section~\ref{sec:orders},
every false implication has a counterexample over some extension
of degree at most $226$. To see all these failures over one field,
the least extension degree is
\[
                  282\,300\,682\,480\,253\,017\,982\,200\,800.
\]
Yet one can recover the correct implications from the base field alone
if one knows that rules with two premises suffice to generate them.
The key is to decide which observed rules to keep. A long rule may
hold only because the field is missing one particular counterexample.
Shorter rules can already have all the witnesses they need.

\paragraph{Observation model.}
Fix a prime power $q$, write $K_m=\F_{q^m}$ inside $K_\infty=\Fk$,
and let $E$ be a finite set of labels. An object is a point of a
specified subset of affine space. Membership in this set and the truth
of each label are given by Boolean combinations of the same list of
at most $s$ distinct \emph{atoms}
\[
                 f_j(x)=0,\qquad f_j\in\F_q[x_1,\ldots,x_v],
                 \qquad \deg f_j\le D.
\]
Boolean constants are free. A negated test uses the same atom.
We count neither Boolean operations nor variables. The formulas are
quantifier-free and all coordinates, including any auxiliary ones,
belong to the point. The \emph{profile} of an object is the set of labels
true at that point. We assume that an observation gives every
profile realized over the chosen field. The cost we study is the
extension degree. Enumerating the points can itself be expensive.

Write $\Sigma_m\subseteq 2^E$ for the profiles over $K_m$, including
$m=\infty$. A rule $S\to i$ has premise $S\subseteq E$ and conclusion
$i\in E$. It holds precisely when $i\in c_m(S)$, where
\begin{equation}\label{eq:closure}
 c_m(S)=\bigcap_{\substack{A\in\Sigma_m\\ S\subseteq A}} A,
 \qquad \bigcap\varnothing=E .
\end{equation}
In particular, a rule holds if no object satisfies its premise.
Our target is the geometric closure $\cl$. A false rule means one
that fails over $K_\infty$. For positive integers $m\mid m'$ we have
$\Sigma_m\subseteq\Sigma_{m'}\subseteq\Sigma_\infty$ and
$\cl\le c_{m'}\le c_m$ pointwise. There need be no such comparison
for two successive degrees. A finite geometric object set has only
finitely many points even over $K_\infty$.

\paragraph{Main bounds.}
Let $W_{q,D}(s)$ be the worst, over all systems and false rules, of
the least degree at which a counterexample exists. Let $H_{q,D}(s)$
be the worst, over systems, of the least $m$ with $c_m=\cl$.
For fixed $q$ the results are as follows.
\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Allowed tests & One counterexample $W_{q,D}(s)$ & One field for all rules $H_{q,D}(s)$\\
\midrule
Affine linear & $\lfloor\log_q((q-1)(s+1)+1)\rfloor$ & $\lfloor\log_q((q-1)(s+1)+1)\rfloor$\\
Quadratic, $s\ge5$ & $2^s$ & $2^{\,2^{\Theta_q(s)}}$\\
Fixed $D>2$ & $2^{\Theta_D(s)}$ & $2^{\,2^{\Theta_{q,D}(s)}}$\\
\bottomrule
\end{tabular}
\end{center}
The table places no restrictions on the geometric object set.
Sections~\ref{sec:linear} and~\ref{sec:single} prove the exact
values. The asymptotic entries describe growth as
$s\to\infty$. Sections~\ref{sec:construction} and~\ref{sec:orders}
give a family over $\Z$ for the double exponential lower
bound. In this family, retaining only the observed rules with at most
$k$ premises and then closing under them works
over the base field for $2\le k\le r-2$, where there are $2r$ labels.
Increasing $k$ to $r-1$ already incurs the full observation cost.
Section~\ref{sec:unary} explains the role of width one.

\paragraph{Relation to earlier work.}
Characteristic models in Horn logic and agreement sets of Armstrong
relations both describe closure systems through intersections
\cite{KKS,BDFS}. The familiar disjoint pairs of conflicting labels
can already require exponentially many characteristic models
\cite[Theorem~4]{KKS}. We ask over which extensions these models
can be realized, and how the cost changes if only short rules
are retained before forward chaining~\cite{ANR}.

The linear calculation uses the blocking bound of Bose and
Burton~\cite{BB}. For nonlinear tests we combine affine
B\'ezout~\cite{Heintz} with the dimension-independent point bound
of Guo, Volk, Jalan and Zuckerman~\cite{GVJZ}. The lower bounds
use two different constructions. A tower of quadratic equations
delays a single witness. A sparse system of geometric sums makes
different witnesses impose different divisibility conditions.
For the latter we use the large factors of multiplicative orders
studied by Yang~\cite[Section~6.1]{Yang}.

\section{Which observations suffice?}\label{sec:local}

For a finite nonempty set $J$ of positive degrees put
\[
             d_J(S)=\bigcap_{m\in J}c_m(S).
\]
This is the closure of the pooled profiles $\bigcup_{m\in J}\Sigma_m$.
Call $J$ a \emph{detector} if $d_J=\cl$. For $h\ge1$ set
\[
 \mu_h=\min\{\max J:J\text{ is a detector},\ |J|\le h\}.
\]
Write $\mu_\infty$ for the same minimum without a cardinality bound.
Every geometric point is defined over a finite extension. Since there
are finitely many profiles, taking a common multiple of one degree per
profile shows that $\mu_1$ is finite. If there are no profiles, degree one suffices.

\subsection{A profile that a rule singles out}

The closed sets of $\cl$ are the intersections of geometric profiles,
including the empty intersection. A proper closed set is
\emph{meet-irreducible} if it cannot be expressed as the intersection
of two strictly larger closed sets. Write $\mathcal M=\MI(\cl)$
for the family of these sets, and put
\[
                  U_A=\{m\ge1:A\in\Sigma_m\}\qquad(A\in\mathcal M).
\]

\begin{theorem}[Several fields]\label{thm:joint}
A set $J$ is a detector precisely when $J\cap U_A\ne\varnothing$
for every $A\in\mathcal M$. The largest first counterexample degree
of any false rule in this system equals
\begin{equation}\label{eq:individual}
                  \mu_\infty=\max_{A\in\mathcal M}\min U_A.
\end{equation}
For any $h\ge1$ we have
\begin{equation}\label{eq:budget}
 \mu_h=\min_{\substack{u_A\in U_A\ (A\in\mathcal M)\\
             \phi:\mathcal M\to\{1,\ldots,h\}}}
             \max_{1\le j\le h}\ \lcm_{\phi(A)=j} u_A .
\end{equation}
Empty least common multiples and empty maxima of degrees are one.
\end{theorem}

\begin{proof}
Every closed set is an intersection of members of $\mathcal M$.
Indeed, split any proper reducible closed set into two larger ones
and repeat. Finiteness terminates the process. Conversely, if
$A\in\mathcal M$ is a finite intersection of closed sets, one of them
must equal $A$. Thus each such $A$ is a geometric profile and must
occur in any generating family of closed sets. This is the
characteristic-model argument of~\cite[Theorem~2]{KKS}, with $E$
supplied by the empty intersection. It proves the detector criterion.

To isolate $A$, use the argument of Beeri, Dowd, Fagin and
Statman~\cite[Theorem~6.1]{BDFS}. Their sets record agreement of
two tuples. Here we apply the same argument to profiles of individual
points. Intersect all closed sets strictly containing $A$.
The result strictly contains $A$ by irreducibility. Choose $i$ in
the difference. Among geometric profiles, exactly $A$ refutes
$A\to i$. Conversely, if $S\to i$ fails, some member of $\mathcal M$
containing $S$ omits $i$, by the intersection representation of
$\cl(S)$. This proves~\eqref{eq:individual}, since one can test
$\min U_A$ separately for each $A$.

Each $U_A$ is closed under taking multiples. Grouping the chosen
witness degrees by $\phi$ and taking a common multiple within each
group gives a detector. In reverse, assign each $A$ to a field
in the detector where it occurs and use that field's degree as $u_A$.
This proves~\eqref{eq:budget}.
\end{proof}

Thus $W_{q,D}(s)$ is the maximum of $\mu_\infty$ over the allowed
systems, while $H_{q,D}(s)$ is the maximum of $\mu_1$.

\paragraph{Why the first degrees alone do not suffice.}
Over $\F_2$ let all points of the affine line be objects. Let $a$
mean $x^3+x^2+1\ne0$, and let $b$ mean both $x^2+x+1\ne0$ and
$x^3+x+1\ne0$. The three polynomials have no roots in $\F_2$,
so they are irreducible. The two indispensable profiles are
$\{a\}$ and $\{b\}$. The former occurs at multiples of $2$ or $3$,
the latter at multiples of $3$. Their first degrees have least
common multiple $6$, but degree $3$ already realizes both.
This is why~\eqref{eq:budget} optimizes over all of $U_A$.

\subsection{Truncating the rules before taking consequences}

The width of $S\to i$ is $|S|$. For a closure $c$ on $E$, start with
$S$ and repeatedly adjoin $i$ whenever the current set contains
a set $T$ with $|T|\le k$ and $i\in c(T)$. The result $[c]_k(S)$
is the least superset stable under those rules, independent of
their order. Write $w(c)=\min\{k:[c]_k=c\}$. Only the original
labels may be used. For $k\ge1$, the condition $w(c)\le k$ is
the usual $k$-ary closure property~\cite[Chapter~II, Definition~4.1]{BS}.
Our convention for $k=0$ gives $[c]_0(S)=S\cup c(\varnothing)$.

\begin{theorem}[Local reconstruction]\label{thm:local}
For every $k\ge0$,
\[
 [d_J]_k=\cl
 \quad\Longleftrightarrow\quad
 \begin{cases}
    w(\cl)\le k,\\
    d_J(T)=\cl(T)\quad\text{for all }T\subseteq E,\ |T|\le k.
 \end{cases}
\]
\end{theorem}
\begin{proof}
The second condition says that each false rule with at most $k$
premises has a counterexample in some observed field.
Every retained rule holds in the generated closure. Equality thus
forces both a generating family of the required width and a witness
against each false rule of that width or less. Conversely, geometric
validity implies validity over every observed field. With the witness
condition the retained rules are precisely the short geometric rules.
The width bound makes their saturation equal to $\cl$.
\end{proof}

\begin{proposition}[Number of observed labels]\label{prop:parity}
Under the promise $w(\cl)\le k$, geometric profile projections to at
most $k+1$ labels determine $\cl$. For $k\ge1$ this is sharp even
when all proper projections of two systems on $k+1$ labels are
reported with multiplicity over every finite extension.
\end{proposition}
\begin{proof}
The truth of $S\to i$ depends only on the projection to
$S\cup\{i\}$. Thus the indicated projections give every rule needed
for saturation. For sharpness take the even and odd parity classes
of binary strings of length $k+1$, regarded as subsets of $E$.
Each given pattern on $j<k+1$ positions has $2^{k-j}$ completions
in either class. A profile $E\setminus\{i\}$ occurs in only one
class, so the rule $E\setminus\{i\}\to i$ distinguishes them.
Every nontrivial rule on $k+1$ labels has width at most $k$.
Realize the classes by points with each coordinate zero or one,
using a Boolean parity condition on the coordinate tests. This
works also in characteristic two.
\end{proof}
The width promise concerns the target. Agreement on short rules
alone cannot in general certify the promise.

\section{The exact affine linear threshold}\label{sec:linear}

An \emph{atom pattern} specifies which tests vanish and which do
not. A pattern determines object membership and all labels.
For $s\ge0$ put
\[
 R_q(s)=\left\lfloor\log_q\big((q-1)(s+1)+1\big)\right\rfloor .
\]
Equivalently, $R_q(s)$ is the largest $r$ with
$1+q+\cdots+q^{r-1}\le s+1$.

\begin{theorem}\label{thm:linear}
Every geometrically realized pattern of at most $s$ affine linear
atoms occurs over $K_m$ for every $m\ge R_q(s)$. In particular
\[
                     W_{q,1}(s)=H_{q,1}(s)=R_q(s).
\]
\end{theorem}
\begin{proof}
Impose the vanishing tests of a realized pattern. By linear algebra
their solution space has affine coordinates over $\F_q$. In these
coordinates let $V$ be the vector space of affine linear forms,
including constants. Each required nonvanishing form is a nonzero
element of $V$. Mark the projective points of those forms and the
point of the constant $1$. There are at most $s+1$ marked points.

We seek an $\F_q$-linear map $V\to K_m$ nonzero on every marked
direction. After scaling to send $1$ to $1$, it is evaluation at
the tuple of images of the coordinate functions. This explains the
extra marked point in the affine problem. Conversely, any point
realizing the pattern gives such a map by evaluation. Resolving
the map into $m$ scalar functionals identifies the least degree for
this pattern with the critical exponent of the marked configuration
in the sense of Crapo and Rota~\cite[Chapter~16]{CR}.

For completeness, the needed blocking bound~\cite{BB} follows by
successive quotients. When $\dim V>m$, the number of projective
points is at least $(q^{m+1}-1)/(q-1)>s+1$. Quotient by an unmarked
line. Every marked direction still has nonzero image, and we mark
those images in the quotient. Repeat until the dimension is at most
$m$, then embed the quotient linearly into $K_m$. The composite map
has the required property. Thus a single degree $R_q(s)$ realizes all
patterns.

For the lower bound set $r=R_q(s)$. Use as objects all tuples of
$r-1$ coordinates. Take one representative of each nonconstant
affine form up to nonzero scaling, using
$(q^r-1)/(q-1)-1$ atoms. Let the sole label be the disjunction of
their zero tests. A counterexample to this label with empty premise
is precisely a tuple such that
\[
                         1,x_1,\ldots,x_{r-1}
              \quad\text{are linearly independent over }\F_q .
\]
It first exists at degree $r$. For $r=1$ the empty disjunction is
false. Since $W_{q,1}(s)\le H_{q,1}(s)$, this proves both equalities.
\end{proof}

\begin{corollary}[Local cost]\label{cor:linear}
Suppose that the object condition uses at most $a$ affine linear
atoms and each label at most $b$. Under $w(\cl)\le k$, put
$L=a+(k+1)b$. Then $[c_{R_q(L)}]_k=\cl$. No smaller maximum
degree suffices uniformly for the procedure of Theorem~\ref{thm:local},
even with arbitrarily many fields.
\end{corollary}
\begin{proof}
The failure of each short rule uses at most $L$ tests, so the upper
bound follows from Theorems~\ref{thm:local} and~\ref{thm:linear}.
For sharpness, partition the forms in the lower-bound example
for $s=L$ among the object condition, $k$ premise labels and a head,
with capacities $a,b,\ldots,b$. The object condition and the premise
labels each require all forms in their own block to be nonzero.
The head requires some form in its block to vanish. The same
independence test now characterizes failure of this rule. There are
only $k+1$ labels, so the promise holds. At degrees below $R_q(L)$
the rule would be retained in error.
\end{proof}

\begin{remark}
For a fixed finite list of integer affine forms, all ranks of the
coefficient and augmented matrices of all subsystems agree with
their rational ranks outside finitely many primes, by the minor
test. These ranks decide consistency of the vanishing conditions and
whether any excluded form vanishes identically on their solution
space. Over an infinite field a finite union of proper hyperplanes
cannot cover that space. Hence geometric patterns agree with those
in characteristic zero at all such primes. When also $p>s$, the equality $R_p(s)=1$ shows that every
such pattern already occurs over $\F_p$.
\end{remark}

\section{One counterexample for nonlinear tests}\label{sec:single}

We first bound the degree needed to realize a single pattern.
The bound will give a common list of fields for all patterns, even
when the coordinates and the tests change from one rule to another.

\begin{lemma}[A common interval of degrees]\label{lem:point}
Let $D\ge2$ and $B=\max\{32,D^s\}$. Every geometrically nonempty
pattern of at most $s$ atoms of degree at most $D$ has a point over
some $K_m$ with
\begin{equation}\label{eq:interval}
                             B/2<m\le B .
\end{equation}
For a pattern consisting of finitely many points, $B=D^s$ suffices
without the cutoff at $32$.
\end{lemma}
\begin{proof}
Suppose $j$ of the tests are required to vanish. The sum of the degrees
of all geometric irreducible components of their common zero set is
at most $D^j$. Indeed, at each step the components contained in the
next hypersurface are retained, and the other components contribute
at most $D$ times their former degree by the affine B\'ezout
inequality~\cite{Heintz}. Repetitions can only lower the sum.

Choose a component $Z$ meeting the required open subset.
Let $\delta$ be its degree and $e$ the size of its orbit under
$q$-Frobenius. The entire orbit contributes to the preceding sum,
so $e\delta\le D^j$. Since $Z$ is fixed by the $e$-th power of
Frobenius, it is defined over $K_e$. For instance, the spaces of
polynomials of each bounded degree in its ideal have reduced
row-echelon bases fixed by this power, by uniqueness of those bases.
Take
\[
                       m=e\lfloor B/e\rfloor,\qquad Q=q^m .
\]
This is the largest multiple of $e$ at most $B$, so $m>B/2$.
If $Z$ has dimension zero its point already works over $K_e$ and
hence over $K_m$. This covers every finite pattern, since a nonempty
open subset of a positive-dimensional component is infinite.

Suppose $Z$ has dimension $u\ge1$. We use the following two point
bounds~\cite[Lemma~4.5, Theorem~4.6 and Appendix~A]{GVJZ}.
An absolutely irreducible affine variety of dimension $u$ and degree
$\delta$ over $\F_Q$ has at least $Q^u/2$ points if $Q\ge20\delta^5$.
An affine set of dimension at most $u-1$ and degree sum $\Delta$
has at most $\Delta Q^{u-1}$ points. The dimension-independent
version of the first estimate is important here. For the second
one can sum the bound for each geometric component separately.

We check that $Q\ge20\delta^5$ even at the lower end of our range.
For $e=1$ use $2^B\ge20B^5$. For $2\le e\le6$ use
$m\ge B-5$ and $2^{B-5}\ge20(B/2)^5$. For $e\ge7$ use
$2^{B/2}\ge20(B/7)^5$. Each inequality holds at $B=32$ and
the ratio of its two sides increases thereafter.

No excluded polynomial vanishes identically on $Z$. Together their
zero sets on $Z$ have degree sum at most $(s-j)D\delta$ and dimension
at most $u-1$. Since $sD\le D^s$ for $s\ge1$ and $D\ge2$, we have
\[
       2(s-j)D\delta\le2B^2<2^{B/2}<Q .
\]
For $s=0$ the left side is zero. Fewer than $Q^u/2$ points have been
excluded, so the pattern occurs.
\end{proof}

\begin{corollary}\label{cor:menu}
For $D\ge2$ and $B$ as in Lemma~\ref{lem:point},
\[
      W_{q,D}(s)\le B,\qquad H_{q,D}(s)\le\lcm(1,\ldots,B).
\]
All the degrees in~\eqref{eq:interval} together detect the closure.
For an object condition with at most $a$ atoms and at most $b$ atoms
per label, under $w(\cl)\le k$ the same list with $s$ replaced by
$L=a+(k+1)b$ suffices for $[d_J]_k=\cl$, independently of the
number of labels and coordinates.
\end{corollary}
\begin{proof}
Apply the lemma to each realized pattern. One common multiple of all
the indicated degrees realizes every pattern by field extension.
For the local assertion apply the lemma to the failure of each
short rule and use Theorem~\ref{thm:local}.
\end{proof}

\begin{theorem}[Quadratic tests]\label{thm:single}
For all prime powers $q$,
\[
                        W_{q,2}(s)=2^s\qquad(s\ge5).
\]
Requiring a base-field object alone leaves the displayed value
unchanged. For finite geometric object sets without a base-point
requirement, the same equality holds for all $s\ge1$.
\end{theorem}
\begin{proof}
Lemma~\ref{lem:point} gives both upper bounds. The condition
$s\ge5$ just ensures $2^s\ge32$. For the lower
bound we use $s$ equations in $s$ coordinates, with one constantly
false label. The empty-premise rule fails as soon as the equations
have a solution. We construct systems for which the solution degrees
are precisely the multiples of $2^s$.

\emph{Odd characteristic.} Choose a generator of $K_2^\times$ and
let $x_1$ satisfy its monic quadratic minimal polynomial over $K_1$.
Each possible $x_1$ is a nonsquare in $K_2$, while $-1$ is a square
there. For $2\le i\le s$ impose $x_i^2=x_{i-1}$. At each step a
nonsquare forces a quadratic extension. The relative norm of $x_i$
is $-x_{i-1}$, a nonsquare in the preceding field. Since a square
has square norm, $x_i$ is again a nonsquare.

\emph{Even characteristic.} Write $\Tr$ for the absolute trace to
$\F_2$ in the field under consideration. Choose $x_0\in K_1^\times$
with $\Tr(x_0)=\Tr(x_0^{-1})=1$. Each condition selects $q/2$ of
the $q-1$ nonzero elements, so they intersect. Use the reciprocal
iteration of Kyuregyan as stated in~\cite[Theorem~1.4]{Ugolini}
\begin{equation}\label{eq:tower}
                    x_i^2+x_{i-1}x_i+1=0\qquad(1\le i\le s).
\end{equation}
After division by $x_{i-1}^2$ the equation would require
$y^2+y=x_{i-1}^{-2}$, impossible in the preceding field since the
right side has trace one. Indeed, $\Tr(z^2)=\Tr(z)$, so
$\Tr(y^2+y)=0$. The two conjugates are mutual inverses
and sum to $x_{i-1}$. Hence the relative traces of $x_i$ and of
$x_i^{-1}$ both equal $x_{i-1}$. Transitivity maintains the two
absolute trace conditions.

In either case each step doubles the degree, and every choice of
roots gives a point in $K_{2^s}$ generating that field. The subfield
criterion gives exactly the stated multiples. There are only
finitely many geometric solutions.

For the version requiring a base-field point take all of $\A^s$
as objects. Let the label say that at least one of the equations
fails. This reuses exactly the same atoms and has precisely the same
counterexamples. The object set is now infinite over $K_\infty$.
\end{proof}

\begin{theorem}[Finite objects with a base-field point]\label{thm:finite}
For every prime power $q$ and $s\ge1$, among systems of at most
$s$ quadratic or linear atoms with a finite geometric object set
and a base-field point, the worst first counterexample degree is
exactly $2^{s-1}$.
\end{theorem}
\begin{proof}
Let $v$ be the number of coordinates. Fix an atom pattern realized by
an object and suppose that $j$ atoms vanish. The pattern is an open
subset of the common zero set of these $j$ equations. Every geometric
component it meets is zero-dimensional, since the pattern is finite.
By the dimension theorem for intersections with hypersurfaces, each
equation can lower the dimension by at most one along a surviving
component. Consequently $v\le j\le s$.

If $v=s$, all atoms vanish on every object. There is only one
profile, realized over the base field, so every false rule already
fails there. Otherwise $v\le s-1$. To count the isolated points of
the chosen pattern, assign each geometric component $Z$ the weight
$2^{\dim Z}\deg Z$. The total starts at $2^v$. A component contained
in the next hypersurface keeps its weight. For a proper cut the
dimension drops by at least one and the sum of degrees increases
by a factor of at most two by B\'ezout. Discarding repetitions or
contained components cannot increase the total. Thus the pattern
has at most $2^v$ points. The Frobenius orbit of any counterexample
stays in its own pattern, giving the upper bound. We need no bound
on the sum over different patterns.

For $s=1$ use the object $x=0$ and a constantly false label.
For $s\ge2$ put $t=s-1$ and write $g_i=0$ for the $t$ equations of
Theorem~\ref{thm:single}, with $g_i$ monic in $x_i$ and $g_1(0)\ne0$.
Define
\[
  h_i=g_i-\frac{g_i(0)}{g_1(0)}g_1\quad(2\le i\le t).
\]
Take the object condition and the sole label $P$ to be
\[
 \bigl((g_1=0)\lor(x_1=0)\bigr)\ \land\
 \bigwedge_{i=2}^t(h_i=0),\qquad P:\ x_1=0 .
\]
These use $t+1=s$ atoms in total, since the label reuses a test.
On $x_1=0$ the equations force $x_2,\ldots,x_t$ successively to
zero in both characteristics. On $x_1\ne0$ they give precisely the
original tower. Thus the geometric object set consists of the origin
and the tower solutions. The first failure of $\varnothing\to P$ is in
degree~$2^t$.
\end{proof}

\begin{corollary}\label{cor:quadraticlocal}
Suppose $D=2$, $L=a+(k+1)b\ge5$ and $w(\cl)\le k$, with the local
atom budgets of Corollary~\ref{cor:menu}. The smallest uniform cap
on the maximum degree for recovery by $[d_J]_k$, allowing arbitrarily
many fields, is exactly $2^L$. If $b\ge1$, this remains true when
a base-field object is required.
\end{corollary}
\begin{proof}
Corollary~\ref{cor:menu} gives the upper bound. Distribute the $L$
tower equations of Theorem~\ref{thm:single} among the object
condition, $k$ premises and the head as in Corollary~\ref{cor:linear}.
Require the assigned equations to hold in the object condition and
each premise. The head states that at least one of its equations
fails. A counterexample requires the whole tower. With $k+1$ labels
the width bound is automatic, and no field of smaller degree
provides that counterexample.

For $b\ge1$, keep $g_1$ in the head's block and replace each
$g_i$ for $i\ge2$ by $h_i$ as in Theorem~\ref{thm:finite}, now
with $t=L$. The full conjunction is unchanged. At the origin
every $h_i$ vanishes and $g_1$ does not, so the origin is a base-field
object satisfying all the premises and the head.
\end{proof}

\section{A quadratic family with a sharp change in width}\label{sec:construction}

For an integer $N\ge2$ write
\[
 \mathcal P_q(N)=\{\ell\le N:\ell\text{ prime},\ \ell\nmid q\},
 \qquad
 o_\ell=\ord_\ell(q),\qquad
 A_q(N)=\lcm_{\ell\in\mathcal P_q(N)}o_\ell .
\]
Here $\ord_\ell(q)$ is the least $m\ge1$ with $q^m\equiv1\pmod\ell$.
The combinatorial starting point is the disjoint-pair example of
Kautz, Kearns and Selman~\cite[proof of Theorem~4]{KKS}, related to
the example in~\cite[p.~44]{BDFS}. Choose one label from each of $r$
pairs to obtain $2^r$ profiles. We realize these profiles by a single
system of quadratic tests over $\Z$. An indexing by integers makes
the prime indices impose divisibility conditions, while a parity
choice makes short rules accessible over the base field.

\begin{theorem}\label{thm:selector}
For every $r\ge4$ there is a system over $\Z$ with $2r$ labels
using at most $3r+2$ quadratic or linear atoms, each with at most
four monomials and coefficients in $\{-1,0,1\}$. Its geometric
object set is finite. One base-field point satisfies every label,
so every premise has a witness. Over each finite base field
$w(\cl)=2$. For every nonempty finite
set $J$ of degrees and $N=2^r$ the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $2\le k\le r-2$, then $[d_J]_k=\cl$.
\item If $k\ge r-1$, then $[d_J]_k=\cl$ if and only if $d_J=\cl$.
\item The equality $d_J=\cl$ holds precisely when each
$\ell\in\mathcal P_q(N)$ has $o_\ell\mid m$ for some $m\in J$.
In particular,
\begin{equation}\label{eq:A}
 c_m=\cl\ \Longleftrightarrow\ A_q(N)\mid m,\qquad
 \mu_1=A_q(N),\qquad
 \mu_\infty=\max_{\ell\in\mathcal P_q(N)}o_\ell .
\end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Encoding an exponent.}
Put $S_e(x)=1+x+\cdots+x^{e-1}$ for $e\ge1$. We use coordinates
$x,w_1,\ldots,w_r,u_1,\ldots,u_{r-1}$ and the abbreviations
$w_0=1$, $u_0=x$. For $x\ne0$ impose the equations
\begin{equation}\label{eq:wire}
                  u_i=1+(x-1)w_i\qquad(1\le i<r).
\end{equation}
At step $1\le i\le r$ require at least one of the two tests
\begin{equation}\label{eq:branch}
 \begin{aligned}
       A_i &: \quad w_i=(1+u_{i-1})w_{i-1},\\
       B_i &: \quad xw_i+1=(1+u_{i-1})w_{i-1}.
 \end{aligned}
\end{equation}
Finally require
\begin{equation}\label{eq:last}
         (w_r=0)\quad\lor\quad
         \big((x=1)\land B_1\land\cdots\land B_r\big).
\end{equation}
Also allow $x=0$ subject to~\eqref{eq:wire} and all the $A_i$,
without~\eqref{eq:last}. This gives exactly one point, with $w_i=1$
and $u_i=0$ wherever defined. Give it every label. Its profile $E$
leaves all intersections unchanged. The two cases share the test
$x=0$, so the total is at most $1+(r-1)+2r+2=3r+2$ atoms.
The equations give the claimed degree and sparsity bounds.

Now take $x\ne0$. Starting with $e_0=1$, put $e_i=2e_{i-1}-b_i$, where $b_i=0$ for
$A_i$ and $b_i=1$ for $B_i$. To see that the choice is unambiguous,
suppose the preceding values are $w_{i-1}=S_e(x)$ and
$u_{i-1}=x^e$. The common right side is
\[
                    (1+x^e)S_e(x)=S_{2e}(x)=1+xS_{2e-1}(x).
\]
The two choices for $w_i$ differ by $x^{2e-1}\ne0$.
Equation~\eqref{eq:wire} restores $u_i=x^{e_i}$ whenever needed.
Thus $w_i=S_{e_i}(x)$ throughout. The terminal exponent is
\[
                    d=e_r=2^r-\sum_{i=1}^r 2^{r-i}b_i .
\]
It runs bijectively through $1,\ldots,2^r$. For a given $x$ and
branch string, all other coordinates are forced.

\emph{Which exponents occur?}
The all-one string gives $d=1$ and admits just $x=1$ by
\eqref{eq:last}. For $d>1$ we require $S_d(x)=0$.
When $x\ne1$, this is $x^d=1$. When $x=1$ it is $d=0$ in the
field. Thus every exponent occurs geometrically, since $S_d$ is
nonconstant with constant term one for $d>1$. There are only finitely
many choices of $x$. In characteristic $p$, cyclicity of
$K_m^\times$ gives the exact test for $d>1$:
\begin{equation}\label{eq:appear}
       d\text{ occurs over }K_m
       \quad\Longleftrightarrow\quad
       p\mid d\quad\text{or}\quad\gcd(d,q^m-1)>1 .
\end{equation}
In particular every even $d$ occurs in the base field, using
$x=-1$ in odd characteristic and $x=1$ in characteristic two.

\emph{Reading the labels.}
For $x\ne0$ use the Boolean bits
\[
              a_i=b_i\quad(i<r),\qquad
              a_r=b_1\oplus\cdots\oplus b_r,
\]
where $\oplus$ is exclusive or on truth values. This is a bijection
of bit strings, and the parity of $a$ is $b_r$. The labels are
$P_i^0,P_i^1$ testing $a_i=0,1$, respectively, using only the tests
$B_i$ from~\eqref{eq:branch}. At $x=0$ both labels in every pair are true, as stipulated
above. This uses just the existing test $x=0$.
Each proper geometric profile consists of one label from each
pair, and every such choice occurs. Over $K_1$ at least all even-parity
strings $a$ occur, since they correspond to even $d$.

If a premise contains at most one label from each pair, its
geometric closure is itself. Indeed, the proper profiles containing
it allow both choices at every unspecified position. A premise
containing a whole pair occurs only at the point with profile $E$,
so it implies all labels. Thus the rules from whole pairs generate
the closure. No empty or singleton premise forces a new label.
This proves $w(\cl)=2$.

To refute a false rule of width $k\le r-2$, satisfy its premise
and set its head false in a proper profile. This prescribes at most $r-1$
positions. A free position can enforce even parity, so a counterexample
exists already over $K_1$. Part~\textup{(i)} follows from
Theorem~\ref{thm:local}.

\emph{When the full cost is necessary.}
If any proper profile is missing from the observations, specify its first
$r-1$ choices as premises and take as head the opposite of its last
choice. The rule holds on the observations and fails geometrically.
Thus equality of closures requires every proper profile, and a
missing one is detected by a rule of width $r-1$. Conversely, if
$d_J=\cl$, every width $k\ge2$ recovers $\cl$. This proves
part~\textup{(ii)}.

By~\eqref{eq:appear}, a prime index $\ell\nmid q$ occurs exactly
at multiples of $o_\ell$. Conversely, for any $d>1$ prime to $p$,
a field realizing a prime divisor of $d$ also realizes $d$.
All other indices occur already over $K_1$. This proves the criterion
and~\eqref{eq:A}.
\end{proof}

\begin{example}\label{ex:small}
Let $q=2$ and $r=4$. The exponent $3$ gives branch string $1101$
and label string $1101$. This profile is absent over $\F_2$ but
present over $\F_4$. Its other completion $1100$ corresponds to
$d=4$ and occurs over $\F_2$. Thus the observed rule
\[
                \{P_1^1,P_2^1,P_3^0\}\ \longrightarrow\ P_4^0
\]
has a nonempty premise locus over the base field and nevertheless
fails geometrically. All rules with at most two premises already
have their correct truth values there.
\end{example}

The truncations $[d_J]_k$ increase pointwise with $k$. They can
reach the target and then exceed it. The extra cost arises from
accepting all observed rules up to the chosen width. An observer
who knows the generating width can still discard longer rules.

\section{The arithmetic cost of simultaneous detection}\label{sec:orders}

We use natural logarithms unless a base is shown. The next lemma
is a fixed-$q$ version of the argument in Yang's
dissertation~\cite[Section~6.1, Lemma~6.1.1 and its proof]{Yang}.
We include the count of distinct large factors since the unary
construction needs them individually.

\begin{lemma}\label{lem:large}
Fix $q\ge2$. For sufficiently large $N$ there are
$\gg_q N^{2/3}/\log N$ distinct primes $\lambda>N^{2/3}$, each
dividing $o_\ell$ for some $\ell\in\mathcal P_q(N)$. In particular,
\begin{equation}\label{eq:growth}
                  N^{2/3}\ll_q\log A_q(N)\ll N .
\end{equation}
\end{lemma}
\begin{proof}
By Fouvry's theorem~\cite{Fouvry}, in the form of
\cite[pp.~87--88, (3.3)]{Fsurvey}, at least $cN/\log N$ primes
$\ell\le N$ have a prime divisor $\lambda>N^{2/3}$ of $\ell-1$,
for every sufficiently large $N$ and an absolute $c>0$.
Omit the finitely many primes dividing $q$.

We use the exceptional-prime argument of
\cite[proof of Lemma~20]{KP}. If $\lambda$ does not divide $o_\ell$,
then $o_\ell\mid(\ell-1)/\lambda$ and $o_\ell<N^{1/3}$.
Every such $\ell$ divides
\[
                      \prod_{1\le j\le N^{1/3}}(q^j-1).
\]
The logarithm of this integer is $O_q(N^{2/3})$, so the number of
distinct exceptional primes is $o_q(N/\log N)$. Each remaining
$\lambda$ serves fewer than $N^{1/3}$ possible $\ell$, by counting
integers congruent to $1$ modulo $\lambda$. This proves the count
of distinct prime divisors of $A_q(N)$. Summing their logarithms
gives the lower bound. For the upper bound use $o_\ell\mid\ell-1$
and the classical Chebyshev estimate
$\log\lcm(1,\ldots,N)=O(N)$.
\end{proof}

\begin{theorem}[Worst-case growth]\label{thm:growth}
For each fixed finite field and fixed $D\ge2$,
\[
 W_{q,D}(s)=2^{\Theta_D(s)},\qquad
 H_{q,D}(s)=2^{\,2^{\Theta_{q,D}(s)}} .
\]
The second estimate holds even if the maximum is restricted to
systems with finite geometric object sets, a base-field point
satisfying all labels,
$w(\cl)=2$ and $[c_1]_2=\cl$.
\end{theorem}
\begin{proof}
The individual bounds follow from Corollary~\ref{cor:menu}
and Theorem~\ref{thm:single}. The same corollary gives
$\log H_{q,D}(s)=O(D^s)$ for large $s$. For the lower bound take
$r=\lfloor(s-2)/3\rfloor$ in Theorem~\ref{thm:selector}.
By~\eqref{eq:growth}, $\log\mu_1\gg_q 2^{2r/3}$.
The estimates concern the growth scale and do not identify the
optimal constant in $\log\log H_{q,D}(s)$.
\end{proof}

\paragraph{Several fields.}
In Theorem~\ref{thm:selector} any detector $J$ satisfies
\[
       A_q(N)\mid\lcm_{m\in J}m,\qquad
       \sum_{m\in J}\log m\ge\log A_q(N).
\]
If every $m\le N^C$ for a fixed $C>0$, at least
$\gg_{q,C}N^{2/3}/\log N$ fields are therefore necessary.
Taking all the distinct $o_\ell$ suffices with $O(N/\log N)$ fields
of degrees below $N$. Divisibility of the pooled least common
multiple alone is insufficient. For $q=2$ and $N=16$, the degrees
$3,4,5$ have least common multiple $60=A_2(16)$, yet none is a
multiple of $o_{11}=10$ or $o_{13}=12$.

\begin{example}[A complete tradeoff]\label{ex:curve}
For $q=2$ and $N=32$, discarding orders dividing other orders leaves
$T=\{8,10,11,12,18,28\}$. A field of degree $m$ covers precisely
the members of $T$ dividing $m$. The optimum for each budget is
\begin{center}
\begin{tabular}{@{}rrl@{}}
\toprule
Fields allowed $h$ & Least maximum degree $\mu_h$ & A detector\\
\midrule
1 & $27\,720$ & $27\,720$\\
2 & $360$ & $308,360$\\
3 & $90$ & $84,88,90$\\
4 & $40$ & $11,28,36,40$\\
$\ge5$ & $28$ & $10,11,18,24,28$\\
\bottomrule
\end{tabular}
\end{center}
The endpoints follow from~\eqref{eq:A}. Below $40$ the five orders
$8,10,11,18,28$ are pairwise incompatible in one field, as each
pair has least common multiple at least $40$. Below $90$ the four
orders $10,11,18,28$ have the same obstruction.

For two fields below $360$, the degree covering $11$ is $11t$ with
$t\le32$. The only pair among the other orders with least common
multiple at most $32$ is $\{8,12\}$. Thus the maximal possible
companions of $11$ are $\{8,12\},\{10\},\{18\},\{28\}$.
The orders left for the other field have least common multiples
$1260,504,840,360$, respectively. None fits. This proves optimality
of every row.
\end{example}

\begin{example}[Sixteen labels]\label{ex:table}
Take $q=2$. Write $L=\mu_\infty$ and let $b$ be the minimum number
of fields attaining that cap. The last row gives the opening example.
\begin{center}
\begin{tabular}{@{}rr r rr@{}}
\toprule
$r$ & $N$ & $\mu_1=A_2(N)$ & $L$ & $b$\\
\midrule
4&16&60&12&2\\
5&32&$27\,720$&28&5\\
6&64&$240\,360\,120$&60&7\\
7&128&$88\,791\,431\,929\,200$&106&14\\
8&256&$282\,300\,682\,480\,253\,017\,982\,200\,800$&226&22\\
\bottomrule
\end{tabular}
\end{center}
The table can be reproduced by multiplying by $2$ modulo each odd
prime up to $N$ until the first return to $1$. To check $b$, scan
the distinct orders in decreasing order, retaining an order whenever
its least common multiple with every retained order exceeds $L$.
This supplies a lower bound. For an upper bound choose as few as possible
of the divisor sets of $1,\ldots,L$ to cover all orders. These two bounds agree in every
displayed row. For example, at $N=256$ a cover is
\[
\begin{split}
  &58,76,82,83,95,96,100,106,119,130,138,\\
  &148,156,162,172,178,180,196,198,204,210,226 .
\end{split}
\]
Replacing $156,198,204$ by $52,99,68$ gives $22$ required orders
whose pairwise least common multiples exceed $226$. 

For $N=64$, the orders maximal under divisibility are
$8,11,23,28,36,52,58,60$. Replacing $8,28$ by $56$ gives seven
fields, and the seven orders other than $8$ are pairwise incompatible.
For $N=128$ the fourteen maximal orders are pairwise incompatible.
For $N=16$ the orders $10$ and $12$ suffice and cannot share a field
of degree at most $12$.
In general, the greedy lower bound need not be sharp.
\end{example}

\section{Why unary generation has a different cost}\label{sec:unary}

With $n$ labels, the width-two example has $2^{n/2}$ indispensable
profiles. A unary closure has at most $n$. This yields a sharp
dependence on the number of fields, even among systems that already
permit local reconstruction over the base field.

\begin{theorem}[Unary generation]\label{thm:unary}
Fix $q$ and $D\ge2$. For all sufficiently large $s$, all
$4\le n\le s$ and all $h\ge1$, the maximum over systems with
at most $s$ atoms, $n$ labels and $w(\cl)\le1$ satisfies
\begin{equation}\label{eq:unary}
                  \max \log_2\mu_h
                  =\Theta_{q,D}\big(s\lceil n/h\rceil\big).
\end{equation}
The lower bound holds with quadratic tests, $w(\cl)=1$,
$[c_1]_1=\cl$ and a finite geometric object set. The labels can
be pairwise distinct as predicates even on the base field. For each
$s,n$ one system gives the lower bound for every $h$.
\end{theorem}

\begin{proof}
For the upper bound let $c=\cl$ be generated by unary and empty
rules. For each $i\notin c(\varnothing)$ the set
\[
                         M_i=\{j:i\notin c(\{j\})\}
\]
is the largest closed set omitting $i$. Indeed, a unary derivation
starts either from an empty rule or from a single initial label.
Thus $i\notin c(M_i)$, and monotonicity and idempotence give
$c(M_i)=M_i$. Any closed set omitting $i$ is contained in $M_i$.
Every closed set $C$ equals $\bigcap_{i\notin C}M_i$, so there are
at most $n$ proper meet-irreducibles. Choose a witness of degree at
most $D^s$ for each of them by Lemma~\ref{lem:point}, for $s\ge5$.
Split the choices as evenly as possible among $h$ groups. Using
\eqref{eq:budget} and bounding a least common multiple by a product,
\[
                        \mu_h\le D^{s\lceil n/h\rceil}.
\]

For the matching construction use $r=\lfloor(s-2)/3\rfloor$ and
$N=2^r$. Keep the objects and branch tests of Theorem~\ref{thm:selector}
and change only the labels. By Lemma~\ref{lem:large}, for all
sufficiently large $s$ we can choose $n$ distinct primes $\ell_i\le N$
prime to $q$ and pairwise distinct primes $\lambda_i>N^{2/3}$
with $\lambda_i\mid o_{\ell_i}$. Indeed the available count exceeds
$s$ and no order below $N$ can contain two such factors. Each
$\ell_i$ is odd, and $2n\le N$.

On $E=\{1,\ldots,n\}$ let $c$ be generated by the single implication
$\{n\}\to1$. Its largest closed sets omitting $i$ and its closures
of singletons are, respectively,
\[
 M_i=\begin{cases}
 E\setminus\{1,n\}&i=1,\\ E\setminus\{i\}&i\ne1,
 \end{cases}
 \qquad
 C_i=\begin{cases}
 \{1,n\}&i=n,\\ \{i\}&i\ne n.
 \end{cases}
\]
Assign profile $M_i$ at exponent $\ell_i$, profile $C_i$ at $2i$,
and $E$ everywhere else. These are Boolean conditions on the
existing tests, since the branch string specifies the exponent.
All profiles are $c$-closed, and the $M_i$ generate every closed set
by intersections. Thus $\cl=c$. The $C_i$ occur over $K_1$, so
all singleton closures are already correct there. Their intersection
is empty, and they distinguish any two labels. Hence $w(\cl)=1$
and $[c_1]_1=\cl$.

For $n\ge4$ all the $M_i$ are distinct from the $C_j$. In the only
equal-size case, $n=4$, we have $M_1=\{2,3\}$ and $C_4=\{1,4\}$.
Each $M_i$ is indispensable, since only this profile refutes
$M_i\to i$. A detector must therefore realize every selected prime
index. Assign each $i$ to an observed degree divisible by
$o_{\ell_i}$. With at most $h$ fields, some degree is divisible by
at least $\lceil n/h\rceil$ distinct primes $\lambda_i$. This gives
\[
                    \log_2\mu_h\ \ge\ \tfrac23 r\lceil n/h\rceil .
\]
Since $r$ is proportional to $s$, the bounds are uniform in $n,h$
in the stated range.
\end{proof}

\begin{example}[Four distinct predicates]\label{ex:unary}
Take $q=2$, $r=7$, $n=4$. Use the same labelling with indices
$7,23,31,127$, whose orders are $3,11,5,7$, respectively. The large
prime condition was used only for the asymptotic estimate. Here the
four orders are pairwise coprime, so
\[
    (\mu_1,\mu_2,\mu_3,\mu_4)=(1155,35,15,11).
\]
Indeed, one field must have degree divisible by their product.
Degrees $33$ and $35$ suffice for two fields. Below $35$,
a degree divisible by $11$ cannot be divisible by $5$ or $7$.
The other degree must then be a multiple of $35$. With three fields
some pair of orders must share one field, and the smallest possible
pair product is $15$. Four fields allow each order separately.
\end{example}

\paragraph{Interpretation.}
For $n$ proportional to $s$, a single field can cost $2^{\Theta(s^2)}$
in degree under a unary promise. Allowing $n$ fields reduces the
worst maximum degree to $2^{\Theta(s)}$. With two premises the
single-field degree can already be doubly exponential for a linear
number of labels. Both lower-bound constructions admit reconstruction
from the base field by retaining the right short rules. The difference
is the number of counterexamples that must coexist when all observed
implications are retained.

\section*{Funding}
This work was supported by the National Natural Science Foundation of
China (grant number 12571003).

\section*{AI use declaration}
During the preparation and revision of this manuscript,
generative AI tools were used to assist with literature searches,
comparisons with related work, the development and refinement
of mathematical proof strategies and arguments, construction
of examples, and revision of the exposition.
The author has independently reviewed and verified the
mathematical statements, proofs, and references, and assumes
full responsibility for the content of the manuscript.


\clearpage
\begin{thebibliography}{99}
\bibitem{ANR}
K. Adaricheva, J. B. Nation and R. Rand,
\href{https://doi.org/10.1016/j.dam.2012.08.031}{Ordered direct implicational basis of a finite closure system},
\emph{Discrete Appl. Math.} \textbf{161} (2013), 707--723.

\bibitem{BDFS}
C. Beeri, M. Dowd, R. Fagin and R. Statman,
\href{https://doi.org/10.1145/2422.322414}{On the structure of Armstrong relations for functional dependencies},
\emph{J. ACM} \textbf{31} (1984), 30--46.

\bibitem{BB}
R. C. Bose and R. C. Burton,
\href{https://doi.org/10.1016/S0021-9800(66)80007-8}{A characterization of flat spaces in a finite geometry and the uniqueness of the Hamming and the MacDonald codes},
\emph{J. Combinatorial Theory} \textbf{1} (1966), 96--104.

\bibitem{BS}
S. Burris and H. P. Sankappanavar,
\href{https://www.math.uwaterloo.ca/~snburris/htdocs/UALG/univ-algebra2012.pdf}{\emph{A Course in Universal Algebra}},
Millennium Edition, 2012 update.

\bibitem{CR}
H. H. Crapo and G.-C. Rota,
\href{https://mitpress.mit.edu/9780262530163/on-the-foundations-of-combinatorial-theory/}{\emph{On the Foundations of Combinatorial Theory: Combinatorial Geometries}},
preliminary edition, MIT Press, Cambridge, MA, 1970.

\bibitem{Fouvry}
\'E. Fouvry, \href{https://doi.org/10.1007/BF01388980}{Th\'eor\`eme de Brun--Titchmarsh; application au
th\'eor\`eme de Fermat}, \emph{Invent. Math.} \textbf{79} (1985), 383--407.

\bibitem{Fsurvey}
\'E. Fouvry,
\href{https://www.numdam.org/article/AST_1987__147-148__79_0.pdf}{Quelques progr\`es r\'ecents en th\'eorie analytique des nombres},
\emph{Ast\'erisque} \textbf{147--148} (1987), 79--93.

\bibitem{GVJZ}
Z. Guo, B. L. Volk, A. Jalan and D. Zuckerman, Extractors for images
of varieties, full version, \href{https://arxiv.org/abs/2211.14497v2}{arXiv:2211.14497v2} (2023).

\bibitem{Heintz}
J. Heintz, \href{https://doi.org/10.1016/0304-3975(83)90002-6}{Definability and fast quantifier elimination in algebraically closed fields},
\emph{Theoret. Comput. Sci.} \textbf{24} (1983), 239--277.

\bibitem{KKS}
H. A. Kautz, M. J. Kearns and B. Selman,
\href{https://cdn.aaai.org/AAAI/1993/AAAI93-006.pdf}{Reasoning with characteristic models},
in \emph{Proceedings of the Eleventh National Conference on Artificial Intelligence},
AAAI Press, 1993, 34--39.

\bibitem{KP}
P. Kurlberg and C. Pomerance,
\href{https://www.impan.pl/shop/en/publication/transaction/download/product/82225}{On the periods of the linear congruential and power generators},
\emph{Acta Arith.} \textbf{119} (2005), 149--169.

\bibitem{Ugolini}
S. Ugolini,
\href{https://doi.org/10.1007/s10587-016-0253-2}{On an iterated construction of irreducible polynomials over finite fields of even characteristic by Kyuregyan},
\emph{Czechoslovak Math. J.} \textbf{66} (2016), 243--250.

\bibitem{Yang}
Y. Yang,
\href{https://escholarship.org/uc/item/09b4347b}{\emph{Shapes of Finite Groups through Covering Properties and Cayley Graphs}},
Ph.D. dissertation, University of California, Los Angeles, 2017.
\end{thebibliography}
\end{document}